\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\jumpProof}[1]{\hyperref[#1]{\textup{Proof}}}
\allowdisplaybreaks[1]
\usetikzlibrary{calc}

\title[Trinomial squares and translated blocks]{Sun's Conjecture 74 on trinomial squares and a congruence for translated blocks}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\keywords{Generalized central trinomial coefficient, supercongruence, complex multiplication, Cartier operator}
\subjclass[2020]{Primary 11B65, 11A07. Secondary 11F11, 11G15}
\hypersetup{pdftitle={Sun's Conjecture 74 on trinomial squares and a congruence for translated blocks},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\dd}{\mathrm d}

\begin{document}
\begin{abstract}
We prove both parts of Sun's Conjecture 74 on squares of generalized
central trinomial coefficients. For an odd prime $p$ outside
$\{3,7,17,31\}$ we evaluate every aligned block of $p$ terms modulo
$p^2$. The block starting at zero recovers Sun's table of binary
quadratic forms, with the additional prime $11$. We first compare a
block with a quotient of periods at a cusp and then evaluate a Hecke
trace at a point of complex multiplication on the modular curve of
level $34$. For the linearly weighted sum we prove odd integrality
after normalization at every positive length and the predicted
congruence modulo $p^2$ for every odd prime other than $7$ and $31$.
A finite divergence identity gives the normalization. The two terms
of the prime formula come from the Cartier action on two residues.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Sun's Conjecture 74 in \cite[p.~63]{sun} concerns two truncations of
one power series. The first records how a prime is represented by
quadratic forms of discriminant $-408$. In the second, a linear
weight replaces this dependence by a single quadratic character and
gives a divisibility assertion even at composite lengths. We treat
these two phenomena by independent arguments.

\subsection*{Notation}
For an indeterminate $x$, let $\CT_x$ extract the coefficient of
$x^0$ in a Laurent polynomial or series. Write $v_p$ for the valuation
with $v_p(p)=1$ and $\Zp$ for the ring of $p$-adic integers.
For $n\ge0$ put
\[
 B_n=\binom{2n}n,\qquad U_n=\CT_x (73+24(x+x^{-1}))^n
 =\sum_{i=0}^{\lfloor n/2\rfloor}\binom n{2i}B_i73^{n-2i}576^i.
\]
Indeed a constant term uses equally many copies of $24x$ and $24/x$.
Thus $U_n=T_n(73,576)$ in Sun's notation. Write
\[
 m=434^2,\qquad a=435257,\qquad b=2800512,\qquad
 c_k=\frac{B_kU_k^2}{m^k},\qquad
 L(n)=\sum_{k=0}^{n-1}(a+bk)c_k.
\]
We reduce rational numbers with denominators prime to $p$ in
$\mathbb Z_p$ and use the Legendre symbol with value zero on multiples of $p$.

\subsection*{Main results}
For an odd prime $p\nmid 3\cdot7\cdot17\cdot31$, set
\[
 h_p=\begin{cases}
 0 & \left(\dfrac{-102}p\right)=-1,\\[2pt]
 4d u^2-2p &p=du^2+(102/d)v^2,\quad d\in\{1,2,3,6\}.
 \end{cases}
\]
The four representations in the second line are alternatives, with $u,v\in\mathbb Z$.
\begin{thm}[Sun's Conjecture 74(i) and translated blocks]\label{plain74}
For every such prime and every integer $j\ge0$ one has
\[
 \sum_{k=pj}^{pj+p-1} c_k \equiv h_p c_j\pmod {p^2}.
\]
\hfill\jumpProof{prove74}
\end{thm}
At $j=0$ we have $c_0=1$, so this gives Sun's unweighted table.
Sun excluded $11$ as well. Here $(-102/11)=-1$ and the block
sum vanishes modulo $121$. Summing the disjoint blocks for
$0\le j<N$ also gives
\[
 \sum_{k=0}^{pN-1}c_k\equiv h_p\sum_{k=0}^{N-1}c_k\pmod{p^2}
 \qquad(N\ge1).
\]

\begin{thm}[Sun's Conjecture 74(ii)]\label{T}
For every integer $n\ge1$,
\[
 \frac{2m^{n-1}}{n B_n}L(n)\in 2\mathbb Z+1 .
\]
For every odd prime $p\ne7,31$,
\[
 L(p)\equiv p\left(466752\left(\frac{-6}{p}\right)-31495\right)\pmod{p^2}.
\]
\hfill\jumpProof{proofT1} (divisibility), \jumpProof{proofT2} (congruence)
\end{thm}

The normalization is precisely Sun's, since
$n\binom{2n-1}{n-1}=nB_n/2$ and
$m^{n-1}L(n)=\sum_{k<n}(a+bk)B_kU_k^2m^{n-1-k}$.
The first assertion has no exclusions on the prime divisors of $n$.

\subsection*{Background}
Ceruicis evaluated the corresponding infinite series for a multiple
of $1/\pi$ in the \emph{Reciprocal of Pi Atlas} \cite{atlas}.
We use the two rational vector fields of that calculation. Applying the fields separately to a
finite polynomial leaves a boundary term whose arithmetic can be read
from residues. We handle the prime divisors of $434$ separately.
For the unweighted sum, the level $34$ parametrization
studied in \cite{lines74} allows us to specialize a modular trace.
Section~\ref{unweighted74} derives all the required modular identities.
The input for the weighted result is an algebraic identity for a
finite sum. No evaluation of the infinite series is required.

\section{Proof strategy and dependencies}
We prove Theorem~\ref{T} first. Section~\ref{finite} isolates the
boundary term. Section~\ref{local} treats its integrality and the
primes dividing the base. Section~\ref{residues} determines the Cartier
action and computes the exceptional prime sums exactly.
We use CM as an abbreviation for complex multiplication.
Sections~\ref{unweighted74} and~\ref{trace74} then prove
Theorem~\ref{plain74}. The key distinction in the trace calculation
is between a canonical branch in the ordinary case and a crossing
of two components in the supersingular case.

\begin{center}
\begin{tikzpicture}[
 box/.style={draw=black!70,rounded corners=2pt,
 text width=38mm,align=center,minimum height=13mm,inner sep=3pt,font=\small},
 endbox/.style={box,thick,fill=black!7},
 ext/.style={box,draw=citeblue,dashed},
 arr/.style={-{Stealth[length=2mm]},draw=citeblue!80,thick}]
\node[ext] (source) at (0,1.85) {Atlas vector fields\\\cite{atlas}};
\node[box] (v) at (0,0) {Finite identity\\Lemma~\ref{fin}};
\draw[arr] (source)--(v);
\node[box] (l) at (-2.35,-2.05) {Local valuations\\Section~\ref{local}};
\node[box] (r) at (2.35,-2.05) {Cartier and residues\\Lemmas~\ref{cartier}, \ref{eigen}};
\node[endbox] (w) at (0,-4.1) {Theorem~\ref{T}\\Weighted sum};
\node[ext] (model) at (7.05,1.85) {Level $34$ and periods\\\cite{lines74,nine74}};
\node[box] (m) at (7.05,0) {Modular identities\\Lemma~\ref{mirror74}};
\node[box] (d) at (7.05,-2.05) {Digit expansion\\Lemma~\ref{cusp74}};
\node[box] (t) at (7.05,-4.1) {Integral Hecke trace\\Lemma~\ref{local74}};
\node[box] (f) at (2.35,-6.15) {CM reduction and\\binary forms};
\node[endbox] (u) at (7.05,-6.15) {Theorem~\ref{plain74}\\Unweighted blocks};
\foreach \a/\b in {v/l,v/r,l/w,r/w,m/d,d/t,t/u,f/u}
 \draw[arr] (\a) -- (\b);
\draw[arr] (l) -- (r);
\draw[arr] (model) -- (m);
\end{tikzpicture}
\end{center}
Arrows point from inputs to conclusions. Shading marks the two
theorems, and dashed boxes mark the sources of formulas derived
again here. The horizontal arrow in the weighted argument supplies the integral
Laurent expansion used for reduction modulo $p$. The vertical arrow
to the trace uses the integral model of the modular correspondence.
The CM node uses the classification of binary quadratic forms.
The checks at primes up to $50000$ are separate from these implications.

\section{A finite constant-term identity}\label{finite}
On the two-dimensional torus with independent coordinates $x,y$ put
\begin{align*}
 X&=(x+x^{-1})/2,\quad Y=(y+y^{-1})/2,\quad
 s=(1+X)/(3-X),\quad t=(1+Y)/(3-Y),\\
 q&=s+t,\quad r=st,\quad Q=217q+242,\quad \alpha=25/217,\quad
 P_0(s)=s(1-s^2),\\
 U&=\frac{(73+48X)(73+48Y)}{217^2}
 =\frac{(s+\alpha)(t+\alpha)}{(1+s)(1+t)},\qquad
 h=1-U=\frac{192Q}{217^2(1+s)(1+t)} .
\end{align*}
Use the volume form $\mu=\dd x/x\wedge\dd y/y$. With $Z^2=QP_0(s)P_0(t)$,
\[
 \frac{\mu}{\sqrt h}=\frac{\pm434}{\sqrt{192}}
 \frac{\dd s\wedge\dd t}{Z}.
\]
To see the change of variables, solve $X=(3s-1)/(1+s)$.
Then $\dd X=4\,\dd s/(1+s)^2$ and
$X^2-1=-8s(1-s)/(1+s)^2$. Since
$(\dd X)^2=(X^2-1)(\dd x/x)^2$, this gives
$(\dd x/x)^2=-2(\dd s)^2/((1+s)^2s(1-s))$.
Use the same formula for $y$ and divide the product of the
two densities by $\sqrt h$. For the field
\[
 V_f=P_0(s)f(s,t)\partial_s+P_0(t)f(t,s)\partial_t
\]
write $\dv,\dv_*$ for divergence relative to $\mu,\mu/\sqrt h$, respectively. If $\Sigma$ adds the expression with $s,t$ interchanged, then
\begin{align*}
 \dv V_f &=\Sigma\left(P_0(s)f_s+(1-s-2s^2)f/2\right),\\
 \dv_* V_f &=\Sigma\left(P_0(s)f_s+
 \left(P_0'(s)/2-217P_0(s)/(2Q)\right)f\right)
 =\dv V_f+V_f(U)/(2h).
\end{align*}
Indeed for a volume form $\lambda\,\dd s\wedge\dd t$ the
$s$-contribution to the divergence is
$\lambda^{-1}\partial_s(\lambda P_0(s)f)$. Its coefficient of $f$
is $P_0'+P_0\partial_s\log\lambda$. For the second density,
$\partial_s\log\lambda=-(217/Q+P_0'/P_0)/2$, giving the second row.
Following \cite[eqs.~(4)--(8)]{atlas} set
\begin{align*}
 D&=13q+14,\quad E=(q-1)(q+2),\quad A=27D^2+16E,\quad B=27D^2-16E,\\
 C&=313q^2+796q+484,\quad F=B^2+3456q(q+2)D^2,\quad G=Fr+(q+1)B^2,\\
 L_0&=339605q^3+1016466q^2+1008828q+331672,\\
 N&=(453q^2+932q+484)B+t(s+3t)L_0 .
\end{align*}
Here $B,D$ without indices are polynomials. Subscripts $s,t$ on a polynomial denote partial derivatives. Direct differentiation gives
\begin{equation}\label{atlasid}
 \dv_*V_{1/q}=-\frac{242q+217(1+3r)}{2Q},\qquad
 \dv_*V_{N/G}=\frac{44-61q}{2Q}.
\end{equation}
For example multiplying the second by $2QG^2$ gives
$\Sigma((QP_0'-217P_0)NG+2QP_0(N_s G-N G_s))=(44-61q)G^2$
by expansion, with $P_0$ evaluated at $s$. Define
\[
 V_q=-434\cdot2431 V_{1/q},\quad V_G=-434\cdot480 V_{N/G},\quad V=V_q+V_G .
\]
Substitution into \eqref{atlasid} yields
\[
 \dv V+\frac{V(U)}{2h}=a+\frac{bU}{2h}.
\]
The specialization $s=t=-\alpha$ has $U=0$.
The denominators $q$ and $G$ there are nonzero, as will also
follow from the explicit evaluation of $G$ in Section~\ref{residues}.
For $i=q,G$ put $a_i=(\dv V_i)(-\alpha,-\alpha)$,
$R_i=2(a_i-\dv V_i)/U$ and $\Phi_i=R_i\mu$. Evaluation gives
\[
 a_q=466752,\quad a_G=-31495,\qquad a_q+a_G=a .
\]

\begin{lemma}\label{fin}
In iterated Laurent series, expanding first at $y=0$ over $\mathbb Q((x))$ and then at $x=0$ for the coefficients, one has
\[
 L(n)=n\frac{B_n}{4^n}\CT_{x,y}\big(U^n(R_q+R_G)\big)\qquad(n\ge1).
\]
\end{lemma}
\begin{proof}
Put $H_n(z)=\sum_{k<n}B_k z^k/4^k$.
For $0\le k<n-1$, the coefficient of $z^k$ in $(1-z)H_n'$ is
\[
 (k+1)\frac{B_{k+1}}{4^{k+1}}-k\frac{B_k}{4^k}
 =\left(\frac{2k+1}{2}-k\right)\frac{B_k}{4^k}.
\]
At $k=n-1$ the first term on the left is absent. Consequently
$(1-z)H'_n(z)=H_n(z)/2-n B_n z^{n-1}/4^n$. Apply the divergence
product rule. The difference on the left below is
$(a-\dv V)H_n(U)+(bU-V(U))H'_n(U)$.
By the identity for $\dv_*V$, one has $bU-V(U)=-2h(a-\dv V)$,
so the two multiples of $H_n(U)$ cancel and we obtain
\[
 aH_n(U)+bUH'_n(U)-\dv(H_n(U)V)
 =n(B_n/4^n)U^{n-1}(V(U)-bU)/h .
\]
The final quotient is $2(a-\dv V)$. Every rational divergence relative to $\mu$ is a sum of logarithmic derivatives $x\partial_x f+y\partial_y g$, with zero constant term in this expansion. Finally the product of the independent
$x,y$ terms gives $\CT U^k=U_k^2/217^{2k}$. Thus
$\CT(aH_n(U)+bUH'_n(U))=L(n)$. On the right use
$2(a-\dv V)=U(R_q+R_G)$ to obtain the stated identity.
\end{proof}

\section{Integrality at all primes}\label{local}
\begin{proof}[Proof of the first assertion of Theorem~\ref{T}]\phantomsection\label{proofT1}
Suppose first $p\ge5$ and $p\nmid217$. The coefficients of $U^{n-1}(a-\dv V)$ are $p$-integral in the prescribed expansion. Indeed $s=-1-8x+O(x^2)$ has integral coefficients and $t$ has the analogous expansion. The constant of $q$ is $-2$, while
\[
 G(s,-1)=-3456s(s-1)(s+1)(13(s-1)+14)^2 .
\]
In the product the linear term of $s+1$ is $-8x$, and the
other factors have constant terms $-3456,-1,-2$ and $144$.
The first nonzero $x$-coefficient is therefore $2^{15}3^5$, a unit. Thus both denominators and their powers have inverses over the iterated integral Laurent series ring. Explicitly, the inverse of a series
$A_0(x)+yA_1(x)+\cdots$ is obtained by factoring out the unit
$A_0(x)\in\Zp((x))^\times$ and expanding the remaining inverse
geometrically in $y$. By Lemma~\ref{fin},
\[
 \frac{2m^{n-1}L(n)}{nB_n}
  =\frac{4m^{n-1}}{4^n}\CT_{x,y} U^{n-1}(a-\dv V)
  \in\Zp.
\]

At $3$ one has $U\equiv1\pmod3$ coefficientwise.
For fixed $j\ge0$ and $k\ge1$ set
$Z_k=2k\binom{k-1}{j}B_k/((2j+1)4^k)$ and set $Z_0=0$.
The ratio $B_{k+1}/B_k=2(2k+1)/(k+1)$ gives
\[
 Z_{k+1}-Z_k=
 \frac{(2k+1)-2(k-j)}{2j+1}\binom kj\frac{B_k}{4^k}.
\]
The formula includes $k=0$ by inspection. Summation yields
\[
 \sum_{k<n}\binom kj\frac{B_k}{4^k}
 =\frac{2n}{2j+1}\binom{n-1}j\frac{B_n}{4^n}
 \qquad(j\ge0).
\]
Expand $U^k$ around $1$, using $k\binom kj=j\binom kj+(j+1)\binom{k}{j+1}$ for the term with $b$. After division by $n B_n/4^n$ the coefficient of $(U-1)^j$
before taking the constant term is
\[
 \frac{2(a+bj)}{2j+1}\binom{n-1}j+
 \frac{2b(j+1)}{2j+3}\binom{n-1}{j+1}.
\]
The factor $(U-1)^j$ cancels the power of $3$ dividing $2j+1$, since $v_3(2j+1)\le j$. The other denominator $2j+3$ has valuation at most $j+1$ and is accompanied by $b$, divisible by $3$.
Indeed $2j+1\le 3^j$ by induction from $j=0$. This proves
$4^n L(n)/(n B_n)\in\mathbb Z_3$, which gives the desired
integrality since $2m^{n-1}/4^n$ is a $3$-adic unit.

At $p=7,31$ put $c=(p-1)/2$. Then $U_c\equiv0\bmod p$ by evaluating
$\sum_i\binom c{2i}B_i73^{c-2i}576^i$. In fact
\[
 U_3=7\cdot91615,\qquad U_{15}=31\cdot91712092126052990500107284455.
\]
If $k$ has $e$ digits equal to $c$, then $2v_p(U_k)\ge e$. To see this, write $T=73+24(x+x^{-1})$, $R_0^*=T$,
\[
 R_j^*(x)=T(x)^{p^j}-T(x^p)^{p^{j-1}}\quad(j\ge1).
\]
These differences are divisible by $p^j$ by Frobenius and induction by powering. In the digit expansion of $T^k$, replace each factor $T^{p^\ell}$ by
$\sum_{j=0}^\ell R_j^*(x^{p^{\ell-j}})$. For clarity, if $k=\sum_\ell k_\ell p^\ell$, the product being
expanded is
\[
 T^k=\prod_{\ell}\prod_{i=1}^{k_\ell}
     \left(\sum_{j=0}^{\ell}R_j^*(x^{p^{\ell-j}})\right).
\]
Each choice of a summand with index $j$ crosses the $j$ cuts between positions $\ell-j$ and $\ell$. At any uncrossed cut before digit $u$, the exponent on the lower side has absolute value less than $p^u$ and the upper side has exponents divisible by $p^u$. Thus constant terms factor at that cut. A piece of length $d\ge2$ costs at least $d-1\ge d/2$ powers of $p$, and a singleton at a specified digit contributes $U_c$.
Indeed the sum of the crossing counts in a piece is at least its
number of internal cuts, and the valuation of the product of the
chosen polynomials is at least that sum. A singleton at position
$\ell$ uses only $j=0$, so its constant term is
$\CT T(x^{p^\ell})^{k_\ell}=U_{k_\ell}$. Thus each term of this
expansion contributes at least $e/2$ to the valuation, in the sense
that its constant coefficient lies in $p^{\lceil e/2\rceil}\Zp$.
Summing these coefficients preserves the bound.

For $0\le k<n$ let $d=n-1-k$, and choose $\ell$ least with $p^\ell\ge2d+1$. Then $\ell\le2d$. Write $b_j=(p^j-1)/2$. By the factorial valuation formula $v_p(nB_n)$ counts levels $j\ge1$ with $n\bmod p^j=0$ or $n\bmod p^j>b_j$, while $v_p(B_k)$ counts those with $k\bmod p^j>b_j$. For a level $j>\ell$ counted only for $nB_n$, put
$w=k\bmod p^j$. We have $w\le b_j$ and
$w+d+1\le b_j+b_\ell+1<p^j$. Thus there is no wraparound in
passing from $k$ to $n$, and we must have $w+d+1>b_j$. This gives $b_j-d\le k\bmod p^j\le b_j$. Thus digits $\ell,\ldots,j-1$ of $k$ equal $c$, since $d\le b_\ell$. The digit assertion follows also by writing
$b_j=b_\ell+c\sum_{i=\ell}^{j-1}p^i$. If there is any such level
take the greatest one, $j_0$. At most $j_0-\ell$ levels above
$\ell$ are counted for $nB_n$ alone, and $j_0-\ell\le e$.
If there is none, their number is zero. The first $\ell$ levels
account for at most $2d$ further contributions. Hence
\[
 v_p(nB_n)\le 2d+v_p(B_k)+2v_p(U_k).
\]
Indeed the summand $m^d(a+bk)B_kU_k^2$ has valuation at least
$2d+v_p(B_k)+2v_p(U_k)$, since $v_p(m)=2$ for these primes.

Finally $v_2(B_k)$ is the binary digit sum $\sigma(k)$. Both $U_k$ and $a+bk$ are odd. The last summand after multiplication has valuation $\sigma(n-1)$, whereas earlier ones have $2d+\sigma(k)>\sigma(n-1)$ since
$\sigma(n-1)\le\sigma(k)+\sigma(d)\le\sigma(k)+d$
and $d>0$. The denominator $nB_n/2=(2n-1)B_{n-1}$ has valuation $\sigma(n-1)$, proving oddness. We have proved integrality at each prime, so the
rational quotient is an integer, and its $2$-adic valuation is zero.
\end{proof}

\section{Cartier residues}\label{residues}
We give the details of the operator used below. Let $k$ be an algebraically closed field of characteristic $p>2$.
\begin{lemma}\label{cartier}
On rational top forms of a smooth curve or surface over $k$ the Cartier operator $\mathcal C$ is additive, satisfies $\mathcal C(f^p\omega)=f\mathcal C(\omega)$, and fixes wedges of logarithmic differentials. In separating coordinates it selects exponents divisible by $p$ in the logarithmic basis, dividing them by $p$ and taking $p$th roots of constant coefficients. It preserves regularity and poles of order at most one at generic points of divisors, and commutes with residues at such poles.
\end{lemma}
\begin{proof}
In a function field $K$ of dimension $d$ the monomials in separating coordinates $u_i$ with exponents $0,\ldots,p-1$ form a basis over $K^p$. This holds first for a rational field, then by separability and equality of the degrees before and after Frobenius. In the basis $\bigwedge_i\dd u_i/u_i$ every monomial with a nonzero exponent is exact by integration in the corresponding coordinate. The zero monomial cannot occur in an exact form by differentiation. The inverse from top forms to top forms modulo exact forms sends
\[
 f\,\dd u_1\wedge\cdots\wedge\dd u_d
 \longmapsto
 [f^p u_1^{p-1}\cdots u_d^{p-1}\dd u_1\wedge\cdots\wedge\dd u_d].
\]
This formula is intrinsic. The assignment $u\mapsto u^{p-1}\dd u$ has closed values, satisfies the Frobenius product rule, and is additive modulo exact forms by differentiating the integral polynomial $((u+v)^p-u^p-v^p)/p$ before reduction. Wedging with closed factors preserves exactness. Thus the rule respects all differential relations and is natural under separable field extensions. Inverting after projection gives $\mathcal C$.

At a generic divisor choose a uniformizer $z$ and, for a surface, lift a separating coordinate of its residue curve. These are separating coordinates, as their differentials are independent along the divisor. The completion is a Laurent series field in $z$ over the residue field, using the lifted coordinate and simple root lifting for the finite separable residue extension. In the basis starting with $\dd z/z$ the operator keeps the multiples of $p$ in the $z$-exponent and applies the residue field operator to their coefficients. This proves the pole and residue assertions. The same coefficient rule follows in iterated Laurent series by grouping exponents modulo $p$.
\end{proof}

Exclude temporarily the primes
\[
 \mathcal E=\{2,3,5,7,11,13,17,31,47,2207,4547\}.
\]
\begin{lemma}\label{eigen}
Over $k=\overline{\mathbb F}_p$ for $p\notin\mathcal E$ one has
\[
 \mathcal C(\Phi_q)=\left(\frac{-6}{p}\right)\Phi_q,\qquad
 \mathcal C(\Phi_G)=\Phi_G .
\]
\end{lemma}
\begin{proof}
We determine divisorial poles on $\mathbb P^1_x\times\mathbb P^1_y$. The form $\mu/U$ has simple poles only at the lines $x,y\in\{-3/8,-8/3\}$, meaning either coordinate takes one of these two values. The only other possible poles of $\Phi_i$ come from $q=0$ or $G=0$. Indeed at $s=\infty$ the unswapped $f$ in both fields is $c(t)/s+O(s^{-2})$, so the linear terms cancel in $\dv V_f$. The swapped term is regular since its numerator has degree at most five in $s$ and $G$ has degree five, with leading coefficient $4547^2(1+t)+3456\cdot13^2t$. The same holds at $t=\infty$.

We next justify use of local equations on the inverse images of
$q=0$ and $G=0$ in the two-dimensional torus.
Both divisors are generically reduced and meet the open set where $h$ is a unit on every component. For $G$ this follows as follows. In $(q,r)$ the linear equation is primitive, since $F(-1)=25$ and a common root of $F,B$ would have $q=0,-2$ or $D=0$, excluded by substitution. Moreover $F$ is nonconstant since $F(0)-25=5324^2-25$ and $F(-2)-25=3888^2-25$ are coprime integers. Consequently the equation in $r$ describes the
graph $r=-(q+1)B^2/F$ over the open set $F\ne0$ and has no component
over a constant value of $q$. On this curve use
\begin{equation}\label{disc}
 (q+2)B^2+3456q^3D^2=QC^2,\qquad F(s-t)^2=(q+2)QC^2 .
\end{equation}
The first is a polynomial identity and the second follows by eliminating $r$. The quadratic lift to $s,t$ is generically separable. Neither coordinate can be constant, since $r=c(q-c)$ would imply $F$ divides $(q+1)B^2$ although $F$ is nonconstant and coprime to it. The lift to $x,y$ is generically unramified since each double cover branches at $0,1$ in the corresponding $s,t$ coordinate. The assertions for $q=0$ follow directly from $t=-s$.

Pass at the generic point of the relevant divisor to an unramified extension with $w=\sqrt h$. Set $\Omega_i=\iota_{V_i}(\mu/w)$, where $\iota$ denotes contraction. This one-form has at most a simple pole there, and $\dd\Omega_i=(\dv_*V_i)\mu/w$ is regular by \eqref{atlasid}. Hence the polar part is $c\,\dd z/z$ for a local equation $z$ of the divisor. Indeed a tangential coefficient with a pole would give a double pole in the differential. We now compute $c$ on each component.

For $q=0$ the residue before the factors $-434\cdot2431$ and $\pm434/\sqrt{192}$ is $P_0(s)/Z$, whose square is $-1/242$. Thus $c$ is a constant with $c^2$ equal to $-6$ times a rational square reduced modulo $p$. For $G=0$ put
\[
 R=\frac{q(q+1)DAB(s-t)}{FC}.
\]
The identities of \cite[eqs.~(5), (11)]{atlas} in this notation are
\begin{equation}\label{sq}
 Z^2=6912R^2,\qquad P_0(s)N(s,t)=-2R G_t,\qquad
 P_0(t)N(t,s)=2R G_s \quad(G=0).
\end{equation}
For the first identity use \eqref{disc} and
$F(1-q+r)=-2q A^2$, $F(1+q+r)=3456q(q+1)(q+2)D^2$ on $G=0$. The second follows by clearing $FC$, inserting $t=q-s$ and reducing by $s^2-qs-(q+1)B^2/F$. The constant and linear coefficients both vanish. The last is its exchange. Thus the residue before the factors $-434\cdot480$ and $\pm434/\sqrt{192}$ is $-2R/Z$. Since $192\cdot6912=1152^2$, the resulting constant belongs to $\mathbb F_p$.

It follows that $c^{1/p}=\chi_i c$ for the claimed signs $\chi_i$. From $\dd(w\Omega_i)=(\dv V_i)\mu$ the residue of $\Phi_i$ is
\[
 2c\,\dd w/U=c\,\dd\log((1+w)/(1-w))
\]
on the divisor. Indeed one may subtract the constant times $\dd z/z$ before differentiating. By Lemma~\ref{cartier} the residue is multiplied by $\chi_i$ under Cartier. This equality descends since the residue extension is separable. In particular $\Phi_i$ has at most simple poles there and the difference $\mathcal C\Phi_i-\chi_i\Phi_i$ is regular there.

The difference now has at most the four simple line poles of $\mu/U$.
There are no hidden zeros of the comparison form. Indeed
\[
 \frac{\mu}{U}=
 \frac{217^2\,\dd x\wedge\dd y}
 {(24x^2+73x+24)(24y^2+73y+24)} .
\]
Each factor in one variable is regular and nonvanishing at infinity,
as seen by inverting that coordinate. Hence the ratio of the
difference to this form has no codimension-one poles. On the smooth
projective surface it is a regular function, hence constant. At each crossing of the four lines one has $s=t=-\alpha$ and
\[
 G(-\alpha,-\alpha)=2^{19}3^6\cdot47^2\cdot2207^2/217^5 .
\]
Both $q,G$ are units there. By definition of $a_i$ the iterated residue of $\Phi_i$ at a crossing vanishes. Lemma~\ref{cartier} preserves that vanishing whereas $\mu/U$ has nonzero iterated residue. The constant is therefore zero.
\end{proof}

\subsection*{Details of the two residues}
We record the reductions used in the proof of Lemma~\ref{eigen}.
For primitivity one has $B(0)=5324$, $B(-2)=3888$ and
$B(-14/13)=5184/169$, units outside $\mathcal E$. Hence
$\gcd(F,B)=1$ by the formula for $F$. The coefficient of $r$ in
$G$ is also prime to $(q+1)B^2$ since $F(-1)=25$.
On $q=0$, the numerator of the contraction before the constant factors
is $P_0(s)\dd t-P_0(t)\dd s=P_0(s)\dd q$ along the divisor.
On $G=0$ the corresponding numerator is
$P_0(s)N(s,t)\dd t-P_0(t)N(t,s)\dd s=-2R\dd G$ by \eqref{sq}.
In both statements the equality is taken in the ambient cotangent
space at the generic point, before passage to differentials on the
divisor. Including the constants from the volume form gives
\[
 c_q^2=-6\left(\frac{434^2\cdot2431}{528}\right)^2,\qquad
 c_G^2=\left(\frac{2\cdot434^2\cdot480}{1152}\right)^2 .
\]
In particular the two Frobenius signs come from the respective
constants on every component. Locally write
$\Omega_i=c_i\,\dd z/z+\beta$ with $\beta$ regular. The polar part of
$\dd(w\Omega_i)$ is $-c_i\,(\dd z/z)\wedge\dd w$. Multiplication by
$-2/U$ yields the residue $2c_i\,\dd w/(1-w^2)$ since the remaining
term $2a_i\mu/U$ is regular at the generic point under consideration.

\begin{proof}[Proof of the second assertion of Theorem~\ref{T}]\phantomsection\label{proofT2}
For primes outside $\mathcal E$ the expansion in Section~\ref{local} reduces coefficientwise. By Lemmas~\ref{cartier} and~\ref{eigen},
\[
 \CT U^p R_i\equiv\chi_i\CT U R_i=2\chi_i a_i\pmod p.
\]
Here the last equality uses the zero constant term of a divergence. For clarity, multiply the form by $U^p$ before
applying Cartier. The result is $U\mathcal C(\Phi_i)$ and the
operator fixes the constant coefficient in $\mathbb F_p$. Also
$B_p=2\prod_{j=1}^{p-1}(p+j)/j\equiv2\pmod p$ and $4^p\equiv4\pmod p$.
Lemma~\ref{fin} now gives
\[
 \frac{L(p)}p\equiv
 \tfrac12(2\chi_q a_q+2\chi_G a_G)=
 466752\left(\frac{-6}{p}\right)-31495\pmod p.
\] At the remaining primes $3,5,11,13,17,47,2207,4547$ direct integer summation gives zero for the least nonnegative residue of the difference modulo $p^2$ in each case. For reproducibility start with $U_0=1,U_1=73$ and iterate
\[
 (k+1)U_{k+1}=73(2k+1)U_k-3025k U_{k-1}.
\]
To derive the recurrence, sum the geometric series in
$z(73+24(x+x^{-1}))$ and take its constant term. Only even
powers of $x+x^{-1}$ contribute. Hence
\[
 \sum_{k\ge0}U_kz^k=
 \frac1{1-73z}\sum_{i\ge0}B_i\left(\frac{24z}{1-73z}\right)^{2i}
 =\frac1{\sqrt{(1-73z)^2-2304z^2}} .
\]
Calling the series $Y$, differentiation gives
$(1-146z+3025z^2)Y'=(73-3025z)Y$. Equating coefficients gives the
displayed recurrence. At each $k<p$ add $(a+bk)B_k U_k^2 (m^{-1}\bmod p^2)^k$ modulo $p^2$ using exact factorial ratios for $B_k$. The residues of the two sides are as follows.
\[
\begin{array}{c|rrrrrrrr}
p&3&5&11&13&17&47&2207&4547\\
\hline
L(p)\bmod p^2&6&10&99&52&102&0&1180745&14968724
\end{array}
\]
The accompanying program implements these finite cases.
This completes the proof of Theorem~\ref{T}.
\end{proof}
\subsection*{Iteration at arbitrary lengths}
The same calculation also gives a two-step congruence. Put $L^*(n)=4^n L(n)/(n B_n)$, a $p$-integer for $p\notin\mathcal E$. For each such prime and every $n\ge1$,
\[
 L^*(p^2 n)\equiv L^*(n)\pmod p .
\]
Indeed $\mathcal C^2\Phi_i=\Phi_i$ for both forms, so each constant term in Lemma~\ref{fin} is unchanged modulo $p$ on replacing $n$ by $p^2n$. If $(-6/p)=1$ the same holds with $pn$ by a single application.

\section{The level 34 curve for the unweighted sum}\label{unweighted74}
We study the unweighted period of Conjecture 74(i).
We use the parametrization of \cite{lines74} and the idea of comparing
a truncation with a modular quotient \cite{beukers74}. We develop three ingredients here, the harmonic
coordinates, the digit expansion and the local trace at a
supersingular point. We give proofs of the needed special cases. In particular we calculate the
harmonic coordinates directly by differential equations. This avoids
any assumption on the integral lattice of a K3 surface.

\subsection*{The modular input}
The notation of the weighted proof is local to
Sections~\ref{finite}--\ref{residues}. For $\tau$ in the complex
upper half-plane put
\[
 q=\exp(2\pi i\tau),\qquad
 \eta_d=\eta(d\tau)=q^{d/24}\prod_{n\ge1}(1-q^{dn})\quad(d\mid34).
\]
We use $X_0(34)$ for the compact modular curve parametrizing
elliptic curves with a cyclic subgroup of order $34$. For $e\mid34$
let $W_e$ be the Atkin--Lehner involution defined by quotienting by
the order-$e$ part of that subgroup, retaining the complementary
part and replacing the order-$e$ part by the dual kernel. We write
$x$ for the parameter on the level $34$ line. Set
\begin{align*}
 f_0&=\frac{\eta_1\eta_2}{\eta_{17}\eta_{34}},&
 k_0&=\left(\frac{\eta_1\eta_{17}}{\eta_2\eta_{34}}\right)^4,&
 F_1&=f_0+17/f_0,&K_3&=k_0+16/k_0,\\
 A&=\frac{K_3+5F_1+18}{F_1+2},&
 T&=1/A,&x&=\frac{2T}{1-T}.
\end{align*}
By \cite[Proposition~6.5 and (6.5)--(6.9)]{lines74}, $A$ is a coordinate
on the full Atkin--Lehner quotient of $X_0(34)$, $T=q+O(q^2)$ is
integral at the cusp and
\begin{align*}
 F_1&=A^2-5A-2,& K_3&=A(A-5)^2-8 .
\end{align*}
The involution $W_2$ fixes $f_0$ and takes $k_0$ to $16/k_0$, and
$W_{17}$ fixes $k_0$ and takes $f_0$ to $17/f_0$. Their product is $W_{34}$.
Put
\begin{align*}
 s&=x(x+2)/4,\qquad t=\frac{4x^2}{(x-2)^2(x^2-2)^2},\\
 a_n(T)&=B_n t^n\left(\sum_{j=0}^n\binom nj^2s^j\right)^2,\qquad
 F=\sum_{n\ge0}a_n(T).
\end{align*}
Here $F$ is first a formal power series at $T=0$. Subsequently we
specialize its rational summands individually, which requires no
analytic continuation of the full series at a prime. The polynomial
inside the square is the constant term of
$((1+z)(1+s/z))^n$, or equivalently of
$(1+s+\sqrt s(z+1/z))^n$. At
$\tau_*=\sqrt{-102}/34$ in the upper half-plane,
\cite[Theorem D, Table~6]{lines74} gives $T=1/9$. Hence $x=1/4$,
$s=9/64$, $t=(64/434)^2$ and $a_n(1/9)=c_n$ since
$64(1+s)=73$ and $64\sqrt s=24$.

Write $\theta=T\,d/dT$, $\partial=q\,d/dq$, and set
\begin{align*}
 G&=(1-T)(1-T-4T^2)(1-9T+16T^2),\\
 J&=T(28-197T-15T^2+1484T^3-1584T^4)/4,\\
 \rho&=(1-2T)(1-2T-T^2)/\sqrt{1-T}.
\end{align*}
Theorem A and Proposition~6.6 of \cite{lines74} give
$F=\rho Z$ with $Z=(\partial\log T)/\sqrt G$, all roots normalized
at the cusp. In particular
\begin{equation}\label{modform74}
 F=M\,\partial\log T,\qquad
 M=\frac{(1-2T)(1-2T-T^2)}{(1-T)T^2(f_0-17/f_0)}.
\end{equation}
Indeed $F_1^2-68=(A^2-A-4)(A^2-9A+16)$. This rationalization is
important because it retains the sign of $M$ under each involution.
We also use the differential identity from the same proposition,
\begin{equation}\label{ode74}
 \mathcal L Z=0,\qquad
 \mathcal L=G\theta^3+\tfrac32(\theta G)\theta^2+
 (\tfrac12\theta^2G-J)\theta-\tfrac12\theta J.
\end{equation}
Here derivatives of coefficients are multiplication operators.
Also $\mathcal L(Z\log q)=0$. In fact with $\delta=\sqrt G\,\theta$,
$\mathcal L$ is $(\delta^3-J\delta-\tfrac12\delta J)/\sqrt G$,
with $\delta J$ acting by multiplication. The proof of
\cite[Proposition~6.6]{lines74} gives $\delta^2\sqrt Z=J\sqrt Z/4$.
Since $\delta\log q=1/Z$, the other solution is $\sqrt Z\log q$,
and products of the two solutions satisfy the third-order equation.
Indeed if $\delta^2u=Ju/4$ and $\delta^2v=Jv/4$, then
\[
 \delta^2(uv)=\tfrac12 Juv+2(\delta u)(\delta v),
 \qquad
 \delta^3(uv)=\tfrac12(\delta J)uv+J\delta(uv).
\]
Taking $u=v=\sqrt Z$ gives $Z$ and taking $v=\sqrt Z\log q$
gives $Z\log q$. The second choice solves the second-order equation
because $2(\delta\sqrt Z)/Z+\sqrt Z\,\delta(1/Z)=0$.

\subsection*{Harmonic coordinates}
Temporarily let $X=(t,s_1,s_2,s_3)$ have independent entries. For
$\mathbf n=(n,k_1,k_2,k_3)$ put
\[
 b_{\mathbf n}=\prod_{i=1}^3\binom n{k_i}^2,\quad
 f=\sum_{\mathbf n} b_{\mathbf n}X^{\mathbf n},\quad
 g_i=\sum_{\mathbf n} b_{i,\mathbf n} X^{\mathbf n}.
\]
The sum is over $n\ge0$ and $0\le k_i\le n$ for $1\le i\le3$.
We use $X^{\mathbf n}=t^n\prod_{i=1}^3 s_i^{k_i}$.
All coefficient families below vanish off that support, and the
coefficient of each power of $t$ is a polynomial in $s_1,s_2,s_3$. With
$H_j=\sum_{l=1}^j1/l$ and $H_0=0$ define
\[
 b_{0,\mathbf n}=2b_{\mathbf n}\sum_{i=1}^3(H_n-H_{n-k_i}),
 \qquad b_{i,\mathbf n}=2b_{\mathbf n}(H_{n-k_i}-H_{k_i})\quad(i>0).
\]
Let $\gamma_i=g_i/f$ and $Q_i=X_i\exp(\gamma_i)$, indexing $t$ by zero.

\begin{lemma}\label{mirror74}
At $X=X(q)=(t,s,s,1)$ on the line above, one has
\[
 f=F,\qquad (Q_0,Q_1,Q_2,Q_3)=(q^2,q,q,1).
\]
\end{lemma}
\begin{proof}
Vandermonde gives the first identity and symmetry gives $g_3=0$ and
$g_1=g_2$. We prove the remaining two logarithmic identities on the
two-variable face $(t,s,s,1)$ before restriction to the line. Put
\[
 u=\frac{s}{(1-s)^2},\quad r=t(1-s)^2,\quad
 y=\frac{1+s}{1-s},\quad N=r\partial_r,\quad K=u\partial_u .
\]
Thus $y^2=1+4u$ and $K=(y^2-1)\partial_y/(2y)$. Each of
$f$, $f\log s+g_1$, $f\log t+g_0$, denoted temporarily by $W$,
satisfies the system of \cite[\S2]{saga74} in the form of
\cite[Lemma~6.2]{nine74},
\begin{align}
 (1-4r)N^2 W&=2rW+6rNW+2rKW+(1+4r)NKW,\label{pde74}\\
 2(1+4u)K^2 W&=4uNW-2(2u+r)KW+(1+8u-4r)NKW.\notag
\end{align}
To check this also for the logarithms, take parameters $\nu=n+\epsilon$
and $\lambda$ to first order, discarding all terms of degree two or
higher in $\epsilon,\lambda$. Use
\[
 Y_\nu^\lambda=(1-s)^{-\nu}\sum_{j\ge0}
       \binom{\nu}{j+\lambda}^{\!2}s^{j+\lambda},
 \qquad
 W=\sum_{n\ge0}\binom{2\nu}{\nu}r^\nu Y_\nu^\lambda Y_\nu^0 .
\]
The binomials are gamma quotients. Squares with $j>n$ have double
zeros. The derivatives in $\lambda,\epsilon$ give the asserted
logarithms, respectively. For the central factor this follows by
differentiating Vandermonde's convolution
$\sum_{k\ge0}\binom\nu k^2=\binom{2\nu}\nu$ near $n$ (Gauss summation
for $\Re\nu>-1/2$). To see the derivatives explicitly, on the
support of $\binom nj$ use the gamma recurrence to obtain
\[
 \left.\partial_\epsilon\log\binom{n+\epsilon}{j+\lambda}^2
 \right|_0=2(H_n-H_{n-j}),\qquad
 \left.\partial_\lambda\log\binom{n+\epsilon}{j+\lambda}^2
 \right|_0=2(H_{n-j}-H_j).
\]
For the last binomial sum in Vandermonde's identity one may
differentiate term by term in a small complex disc about $n$.
Indeed the reflection formula gives
$\binom{\nu}{k}=(-1)^k\Gamma(k-\nu)/(\Gamma(-\nu)\Gamma(k+1))$
for large $k$ and the ratio is $O(k^{-1-\Re\nu})$ uniformly on
compact subsets. The squared terms thus converge normally. In the
other factors $r^\nu(1-s)^{-2\nu}=t^\nu$, so the two derivatives
of the powers themselves give $\log t$ and $\log s$.
For either choice of superscript and $n\ge1$, direct comparison gives
\[
 K Y_\nu=\frac{\nu}2(Y_\nu-Y_{\nu-1}/y),\qquad
 K Y_{\nu-1}=\frac{\nu}2(Y_\nu/y-Y_{\nu-1}).
\]
Indeed $K=(s/y)\partial_s$ and one uses
$\binom{\nu-1}z=(1-z/\nu)\binom{\nu}z$ and
$z\binom{\nu}z=\nu\binom{\nu-1}{z-1}$, the omitted lower boundary
having a factor $\lambda^2$. For $V_\nu=Y_\nu^\lambda Y_\nu^0$ the
two rules and the product rule give
\begin{align*}
 (\nu-K)V_\nu&=(\nu+K)V_{\nu-1},\\
 \left(2y^2 K^2+(y^2-1)K-(2y^2-1)\nu K
            -(y^2-1)\nu\right)V_\nu&=-\nu K V_{\nu-1}.
\end{align*}
For example, put $Y=Y_\nu^\lambda$, $Z_1=Y_\nu^0$,
$Y_-=Y_{\nu-1}^\lambda$, $Z_-=Y_{\nu-1}^0$. Then
\[
 (\nu-K)V_\nu=\frac{\nu}{2y}(Y_-Z_1+YZ_-)
             =(\nu+K)V_{\nu-1}.
\]
For the second identity, differentiate the middle expression using
\[
 K(Y_-Z_1+YZ_-)=\nu(V_\nu-V_{\nu-1})/y,\qquad
 K(1/y)=-(y^2-1)/(2y^3),
\]
and eliminate $\nu V_{\nu-1}$ by the first identity.
The central factors $C_\nu=\binom{2\nu}\nu$ have
$\nu C_\nu=2(2\nu-1)C_{\nu-1}$. Multiplication by these factors
turns the first identity into the coefficient of $r^\nu$ in the
first row of \eqref{pde74}, since
$2+6(\nu-1)+4(\nu-1)^2=2\nu(2\nu-1)$.
For the second row the shifted coefficient of $K V_{\nu-1}$ is
$-2-4(\nu-1)=-2(2\nu-1)$.
At $n=0$ substitute
$V_\epsilon=1+\lambda\log s-2\epsilon\log(1-s)$ directly.
In this case $K V_\epsilon=\lambda/y+\epsilon(1-1/y)$ and
$K^2 V_\epsilon=2u(\epsilon-\lambda)/y^3$. The $N^2$ and $NK$
terms vanish, and the second row becomes
$4u(\epsilon-\lambda)/y=4u\epsilon-4uK V_\epsilon$.
This proves the system.

Here is an explicit elimination on the line. Write $\mathbf w=(W,NW,KW,NKW)^t$
and let $e_i$ be the four coordinate rows, starting at zero. Let $P,R$
be the two rows expressing $N^2W,K^2W$ from \eqref{pde74}. The
differentiation matrices for $N,K$ have first three rows
$(e_1,P,e_3)$ and $(e_2,e_3,R)$ respectively. Their last rows $v,w$
are determined by
\begin{align*}
 v-P_3w&=KP+P_0e_2+P_1e_3+P_2R,\\
 w-R_3v&=NR+R_0e_1+R_1P+R_2e_3 .
\end{align*}
The determinant $1-P_3R_3$ is $1/2$ at $u=r=0$. Call these
matrices $M_N,M_K$. For explicit computation, if $\mathbf h_1,\mathbf h_2$
denote the right sides, then
\[
 v=\frac{\mathbf h_1+P_3\mathbf h_2}{1-P_3R_3},\qquad
 w=\frac{\mathbf h_2+R_3\mathbf h_1}{1-P_3R_3}.
\]
After substitution of the line put
\[
 C=(\theta\log r)M_N+(\theta\log u)M_K-(\theta\log\rho)I,
 \qquad l_0=e_0,\qquad l_{i+1}=\theta l_i+l_i C .
\]
Thus $\theta^i(W/\rho)=l_i\mathbf w/\rho$ by induction.
In evaluating the recursion in $x$ use $T=x/(x+2)$, hence
$\theta=x(x+2)\partial_x/2$. The rational identity
\[
 G l_3+\tfrac32(\theta G)l_2+
  (\tfrac12\theta^2G-J)l_1-\tfrac12(\theta J)l_0=0
\]
follows by the displayed recursion and cancellation in $\mathbb Q(x)$.
The exact calculation is supplied in \texttt{level74.py}.
Thus $\mathcal L(W/\rho)=0$ for all three series. Since
$s=q+O(q^2)$ and $t=q^2+O(q^3)$, subtracting $Z\log q$ or
$2Z\log q$ from the respective logarithmic solutions gives ordinary
power series with zero constant term. Both vanish by the indicial
polynomial $z^3$ of \eqref{ode74}. This proves the lemma.
\end{proof}

\subsection*{Verification of the modular input}
For completeness we give the level 34 calculation underlying
\cite{lines74}. This also gives a short way to select the CM value
without numerical approximation. The differential calculation above
through the identity of four rows uses only the rational functions
$t,s,\rho,G,J$ of $T$. In particular the fact that
$\mathcal L(F/\rho)=0$ is independent of the modular identification.

\emph{The coordinate.}
For $f_0,k_0$ the triples
$(\sum d r_d,\sum (34/d)r_d,\prod d^{r_d})$ of the eta exponents
are $(-48,48,17^{-2})$ and $(-72,72,4^{-4})$. The first two sums are multiples of $24$, the total exponent is
zero in each case, and the third entries are squares. By the eta quotient
criterion \cite[Theorem~1.64]{ono74}, both are modular functions for
$\Gamma_0(34)$, with no zeros or poles on the upper half-plane.
Fricke inversion by $\tau\mapsto-1/(34\tau)$ sends them to
$17/f_0$ and $16/k_0$ by the inversion formula for $\eta$.
For $W_2,W_{17}$ take the matrices
\[
 \begin{pmatrix}10&-3\\34&-10\end{pmatrix},
 \qquad
 \begin{pmatrix}17&-9\\34&-17\end{pmatrix}.
\]
For $d\mid34$ put $g=(d,e)$ and $d^*=ed/g^2$. Then
$\operatorname{diag}(d,1)W_e\operatorname{diag}(1/d^*,1)/g$
has integral entries and determinant one. The eta transformation
therefore permutes the subscripts $d\mapsto d^*$ up to constants
and a common weight factor. The weight cancels in the quotients.
Thus $W_2$ fixes $f_0$ and $W_{17}$ fixes $k_0$ up to constants.
Each matrix has a fixed point in the upper half-plane, so each
constant is one. The product acts as $W_{34}$, giving the other
two transformations.

The four cusps at squarefree level $34$ have denominators labelled
by the divisors of $34$ and form one orbit under these involutions.
Indeed the images of infinity under $1,W_2,W_{17},W_{34}$ have
denominators of greatest common divisor $34,17,2,1$ with $34$.
Consequently $F_1,K_3$ descend to the quotient, with poles only at
its single cusp, of orders two and three. Let
\[
 V=q^2(F_1+2),\qquad H=q^3(K_3+5F_1+18).
\]
They have integral expansions with constant term one. Multiplication
of the eta products through degree six gives
\[
 H^2-5qHV-V^3\equiv0\pmod{q^7},\qquad
 H/V\equiv 1+2q+3q^2+2q^3+5q^4+6q^5+12q^6\pmod{q^7}.
\]
After division by $q^6$ the first expression is
\[
 (K_3+5F_1+18)^2-5(K_3+5F_1+18)(F_1+2)-(F_1+2)^3 ,
\]
a polynomial in $F_1,K_3$ vanishing at the cusp. It has no other poles and hence is
identically zero. Thus $A=H/(qV)$ satisfies $A^2-5A-2=F_1$,
which rules out poles away from the cusp. Its simple pole proves
it is a coordinate. Substitution gives $K_3=A(A-5)^2-8$. All
functions on $X_0(34)$ used here are defined over $\mathbb Q$ by
their rational expansions at the rational cusp at infinity.

\emph{The CM value.}
Take the product $\prod_D(A-A_D)$ over order-three subgroups of
the source, using the induced level on each target. The product
is invariant on the quotient, since the order-three quotient
commutes with the level involutions by coprimality. It has no
poles off the cusp. The four target arguments are $3\tau$ and
$(\tau+i)/3$ for $0\le i<3$. The pole order of the product is
therefore six. Its polynomial in $A$ is
\begin{equation}\label{diagonal74}
 \prod_D(A-A_D)=-(A-9)(A-1)^2(A^3-A^2-5A+9).
\end{equation}
Here is a way to verify all seven coefficients. Set $a(q)=qA(q)$,
$Q^3=q$, and decompose
\[
 a(Q^3)-Q^2a(Q)=b_0(q)+Q b_1(q)+Q^2 b_2(q).
\]
Multiplication over the three choices of $Q$ gives the product in
\eqref{diagonal74}, multiplied by $q^6$, as
\[
 (q^2a(q)-a(q^3))(b_0^3+qb_1^3+q^2b_2^3-3qb_0b_1b_2).
\]
Use the eta products through degree 18. Successive subtraction of
multiples of $q^{6-i}a(q)^i$ for $i=6,5,\ldots,0$ gives the
coefficients $-1,12,-25,-36,185,-216,81$, as claimed.
At $\tau_*$ one has $-1/(34\tau_*)=\tau_*/3$, so the product
vanishes. Both eta quotients are positive on the positive imaginary
axis. Hence $A-5=(K_3+8)/(F_1+2)>0$, and the only root greater
than five is nine.

\emph{The modular differential equation.}
Write $E=\partial\log T$ and
\[
 S=\frac{2E\,\partial^2E-3(\partial E)^2}{E^4},\qquad
 R(T)=\frac{4GJ+4G\theta^2G-3(\theta G)^2}{4G^2}.
\]
For a determinant-one representative $\gamma$ of a transformation
of the quotient set $j=c\tau+d$ from its bottom row and
$\kappa=c/(2\pi i)$. Invariance of $T$ gives $E(\gamma\tau)=j^2E(\tau)$.
Differentiation, using $\gamma'=1/j^2$, gives
\[
 (\partial E)(\gamma\tau)=j^4\partial E+2\kappa j^3 E,\qquad
 (\partial^2 E)(\gamma\tau)=j^6\partial^2 E+
      6\kappa j^5\partial E+6\kappa^2j^4 E .
\]
The terms containing $\kappa$ cancel in the numerator of $S$,
so both numerator and denominator transform with weight eight.
Away from the cusp and $A=0$, the only possible poles of $S$
are elliptic points. Indeed $A$ is a coordinate on the quotient.
At such a point of order $e$ the function $E$ has order $e-1$ in
$\tau$, so $S$ has pole order at most $2e$ in $\tau$ and at most
two on the quotient. At $A=0$ the simple pole of $E$ gives a
regular ratio, and at the cusp $E=1+O(q)$. The hyperbolic area
divided by $2\pi$ is $54/(6\cdot4)$ by the index of $\Gamma_0(34)$
and the order of the involution group. The quotient has genus zero
and one cusp. Thus the area formula gives
$\sum(1-1/e)=1+54/24$, allowing at most six elliptic points.
There are at most twelve poles of $S$ counted with multiplicity,
and at most ten of $R$, since $\deg G=\deg J=5$.

The following finite check therefore suffices. Form $E=1-\partial a/a$
and $T=q/a$ using the eta products modulo $q^{24}$. Exact multiplication
gives
\[
 4G^2\big(2E\,\partial^2E-3(\partial E)^2\big)
 -E^4\big(4GJ+4G\theta^2G-3(\theta G)^2\big)
 \equiv0\pmod{q^{24}} .
\]
Both $E,G$ have constant term one. The difference $S-R(T)$ has a
zero of order at least 24, exceeding the pole bound 22, so vanishes
identically. Putting $Z=E/\sqrt G$ and using $\partial=E\theta$
in the product rule, set $g=(\theta G)/G$. Then
$\partial\log Z=\partial\log E-Eg/2$, so
\[
 \frac{2\partial^2\log Z-(\partial\log Z)^2}{Z^2}
   =G\left(S-\theta g-\tfrac14g^2\right)=J .
\]
In particular
\[
 2Z\,\partial^2Z-3(\partial Z)^2=JZ^4 .
\]
Since $\partial=Z\delta$, this is $\delta^2\sqrt Z=J\sqrt Z/4$.
It implies \eqref{ode74} by the symmetric square calculation above.
Finally $F/\rho$ and $Z$ have constant term one and satisfy the
same third-order equation with indicial polynomial $z^3$, so they
coincide. This completes the verification. The three finite cusp
calculations can be reproduced with \texttt{python3 input74.py}
using integer arithmetic only.

\subsection*{A congruence in the cusp parameter}
Write $f_j$ for the part of $f$ with first index $j$, and put
$D_i=X_i\partial_{X_i}$. We include the digit argument at precision
two to make explicit why the special substitution works even for the
upper indices of a block.
\begin{lemma}\label{cusp74}
For $p\ge5$ and $j\ge0$,
\[
 \sum_{k=pj}^{pj+p-1} a_k(T(q))
 \equiv \frac{F(q)}{F(q^p)}\,a_j(T(q^p))\pmod {p^2}
\]
as series at $q=0$. Here $F(q)$ denotes $F$ evaluated at $T(q)$.
\end{lemma}
\begin{proof}
Use the independent variables first. Let $H,H_i^*$ be the parts of
$f,g_i$ with $n<p$, respectively. For a digit vector
$\mathbf a=(a_0,a_1,a_2,a_3)$ with $0\le a_i<p$, we construct a restricted series $V_{\mathbf a}$
in the four indices with
\begin{align}
 b_{p\mathbf n+\mathbf a}
    &=V_{\mathbf a}(\mathbf n)b_{\mathbf n},\label{d74}\\
 p b_{i,p\mathbf n+\mathbf a}
    &=V_{\mathbf a}(\mathbf n)b_{i,\mathbf n}
      +(\partial_i V_{\mathbf a})(\mathbf n)b_{\mathbf n},\notag\\
 V_{\mathbf a}(\mathbf n)
    &\equiv b_{\mathbf a}+p\sum_i b_{i,\mathbf a} n_i
         \pmod {p^2}.\notag
\end{align}
Here $n_0=n$, $n_i=k_i$ for $i>0$, and $\partial_i$ in this formula
differentiates the corresponding index. By a restricted series we
mean a series with integral $p$-adic coefficients tending to zero
with the total degree. Congruences of such series below are
coefficientwise, so dividing the remainder in the last line of
\eqref{d74} by $p^2$ again gives an integral restricted series.

For details, normalize the prime-to-$p$ factorial of $pl$ by dividing
by $((p-1)!)^l$. Its logarithm is
\[
 \sum_{h\ge1}\frac{(-1)^{h-1}p^h}h
       \left(\sum_{a=1}^{p-1}a^{-h}\right)
       \left(\sum_{\nu=0}^{l-1}\nu^h\right).
\]
Indeed the normalized product is
$\prod_{i=0}^{l-1}\prod_{a=1}^{p-1}(1+pi/a)$.
For $(X)_j=X(X-1)\cdots(X-j+1)$, expansion of $X^h$ in the
$(X)_j$ has integral coefficients since
$X(X)_j=(X)_{j+1}+j(X)_j$. Also
$\sum_{\nu=0}^{l-1}(\nu)_j=(l)_{j+1}/(j+1)$ by telescoping.
Summing in the falling-factorial basis therefore loses at most
$\lfloor\log_p(h+1)\rfloor$ digits. Thus each polynomial term has
valuation at least two, using $\sum a^{-1}\equiv0\bmod p$ at $h=1$,
and for $h\ge2$ using
$h-v_p(h)-\lfloor\log_p(h+1)\rfloor\ge2$.
For $h=2,3$ this is direct. For $h\ge4$ the two losses together
are at most $2\log_5(h+1)\le h-2$. The bounds tend to infinity.
Write $U(l)$ for the exponential
of the series. The exponential converges in the same restricted
power series ring since the term of degree $i$ in the exponential
has valuation at least $2i-v_p(i!)$.
For $-p<c<p$ let
\[
 U_c(l)=U(l)
 \begin{cases}
 \prod_{a=1}^c(pl+a),&c\ge0,\\
 \prod_{a=c+1}^{-1}(pl+a)^{-1},&c<0 .
 \end{cases}
\]
For each $i>0$ take the square of
\[
 \frac{U_{a_0}(n)}
 {U_{a_i}(k_i)U_{a_0-a_i}(n-k_i)}
 \begin{cases}
 1,&a_0\ge a_i,\\
 p(n-k_i),&a_0<a_i.
 \end{cases}
\]
Their product is $V_{\mathbf a}$. Separating the multiples of $p$
in the factorials gives the first identity. In fact
$(pl)!=p^l l!((p-1)!)^l U(l)$, and for $c<0$ the factorial
$(pl+c)!$ omits the factor $pl$ as well as the factors $pl+a$
for $c<a<0$. Hence a negative difference $a_0-a_i$ supplies the
displayed factor $p(n-k_i)$. Expanding the short
products gives the last identity. In detail, if $a_i\le a_0$ for all $i$,
write $U_c(l)\equiv c!(1+plH_c)\bmod p^2$ for $c\ge0$. The square of
the $i$th ratio then has linear correction
\[
 2p\big(n(H_{a_0}-H_{a_0-a_i})+
 k_i(H_{a_0-a_i}-H_{a_i})\big)
\]
relative to its constant term. Summing these corrections gives the
claimed harmonic coefficients. If any $a_i>a_0$, the explicit square
of $p(n-k_i)$ gives divisibility by $p^2$ and all the corresponding
low-digit coefficients vanish. The logarithmic derivative of $U(l)$ differs
from its value at zero by $p\sum_{1\le i\le pl,\ p\nmid i}1/i$, by
differentiating the unit-step difference and summing. The constant
cancels in the factorial ratios. More precisely let
$\widetilde U_c(l)=U_c(l)$ for $c\ge0$ and
$\widetilde U_c(l)=U_c(l)/(pl)$ for $c<0$. Whenever $pl+c\ge0$,
\[
 (\log\widetilde U_c)'(l)-(\log U)'(0)=pH_{pl+c}-H_l .
\]
For $c<0$ the extra term $-1/l$ removes the last multiple of $p$.
Differentiating the product gives the middle identity. An invalid
lower digit on $n=k_i$ produces a double zero, and outside the support
of $\mathbf n$ both coefficient families vanish.

Put $Z'=X^p$ componentwise. We claim that
all $D_i\gamma_j$ are integral and
\begin{equation}\label{hm74}
 p\gamma_j(X)-\gamma_j(Z')\equiv p\sum_i\frac{H_i^*}H
   \big(\delta_{ij}+(D_i\gamma_j)(Z')\big)\pmod{p^2}.
\end{equation}
Indeed multiply the left side by $f(X)$. The contribution from
$\mathbf a$ is $X^{\mathbf a}$ times
\[
 [V_{\mathbf a}(D),\gamma_j]f+
                (\partial_j V_{\mathbf a})(D)f
\]
evaluated at $Z'$, where the commutator uses multiplication by
$\gamma_j$. For an integral restricted series $V$, the multiplier on
a pair of indices $\mathbf m,\mathbf b$ of $f,\gamma_j$ in the
commutator is $V(\mathbf m+\mathbf b)-V(\mathbf m)$, in the ideal
generated by the entries of $\mathbf b$. At positive $t$-degree $l$
only coefficients of $\gamma_j$ of degree at most $l/p$ occur on the
right. Inductively the commutator is therefore integral, even for the
remainder of \eqref{d74} after division by $p^2$. Substitution of the
affine terms, with $f(X)\equiv Hf(Z')\bmod p$, proves \eqref{hm74}
through that degree. More explicitly the constant multiplier commutes with $\gamma_j$,
while the linear term gives
$[D_i,\gamma_j]f=(D_i\gamma_j)f$. The term from $\partial_j$ gives
the Kronecker delta. For the remainder write the difference of its
two evaluations as $\sum b_i W_i$, with integral $W_i$ by telescoping
one argument at a time. Each $b_i$ multiplies the corresponding
coefficient of $\gamma_j$ to give a coefficient of $D_i\gamma_j$,
already integral at the lower degree. Thus
$p\gamma_j(X)-\gamma_j(Z')$ lies in $p$ times the integral series
through degree $l$. Apply $D_i$ and divide by $p$. The resulting
difference $(D_i\gamma_j)(X)-(D_i\gamma_j)(Z')$ is integral through
degree $l$, and the second term only uses degrees at most $l/p$.
This proves the induction step. The induction starts
with $\gamma_j$ of zero constant term in $t$.

Now take $X=X(q)$, $Y=X(q^p)$. Every ratio $Y_i/Z'_i$ is in
$1+pq\Zp[[q]]$ by the integral expansions with leading coefficient
one. Put $l_i=\log(Y_i/Z'_i)$. By Lemma~\ref{mirror74},
\[
 p\gamma_j(X)-\gamma_j(Z')=l_j+\gamma_j(Y)-\gamma_j(Z')
 \equiv\sum_i l_i\big(\delta_{ij}+(D_i\gamma_j)(Z')\big)\pmod{p^2}.
\]
The Taylor terms of order $h\ge2$ have valuation at least
$h-v_p(h!)\ge2$. The matrix has constant term the identity because every
$D_i\gamma_j$ has positive $t$-order and $t(q)$ has positive
$q$-order. Its determinant is therefore a unit of $\Zp[[q]]$, so
$l_i\equiv pH_i^*/H\bmod p^2$. Finally \eqref{d74} with upper
first index $j$ gives
\[
 \sum_{k=pj}^{pj+p-1} f_k(X)
 \equiv Hf_j(Z')+p\sum_i H_i^*(D_i f_j)(Z')
 \equiv H f_j(Y)\pmod {p^2}.
\]
Summing over $j$ identifies $H$ with $F(q)/F(q^p)$ to this precision.
\end{proof}

\section{The Hecke trace at the CM point}\label{trace74}
Let $P$ be the point of $X_0(34)$ defined by $\tau_*$ and fix a
prime of Theorem~\ref{plain74}. The extra letter $E$ in the
following moduli pair denotes the elliptic curve.
The symbols $M,T$ keep the meanings of \eqref{modform74} and
Section~\ref{unweighted74}. On the modular
correspondence with source $(E,C)$ and cyclic kernel $D$ of order $p$,
write $T_D,M_D$ for the values at the target $(E/D,(C+D)/D)$. Define
the rational functions
\[
 R_D=p\,\frac{\dd\log T}{\dd\log T_D},\qquad
 \mathcal T_j=M\sum_D\frac{R_D}{M_D}a_j(T_D).
\]
The ratio is taken on the correspondence. The sum is the function
field trace to the source. For $e\mid34$, transport along the quotient of degree $e$ bijects the order-$p$ subgroups. The quotients commute with their induced levels by coprimality. The lifted $W_e$ thus preserves $T,T_D$ and their differential ratio, and multiplies $M,M_D$ by the same sign. Hence the trace is invariant under all the involutions. Since it is defined over $\mathbb Q$, it belongs to $\mathbb Q(A)$. Once regularity at $P$ is established, $\mathcal T_j(P)$ is rational because $A(P)=9$.

\begin{lemma}\label{local74}
For the primes of Theorem~\ref{plain74}, in the local ring of the
smooth integral modular curve at the reduction of $P$ we have
\[
 \sum_{k=pj}^{pj+p-1}a_k(T)\equiv\mathcal T_j\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
We first check the parameters. On the smooth compactified coarse
curve $X_0(34)$ over $\Zp$ the four cusps remain distinct and the
geometric special fibre is irreducible, by the prime-to-$p$ modular
curve theorem \cite[Chapters~8, 10]{km74}. To spell out this
application, one may first add full level three for the fine moduli
space. The cusp widths divide $3\cdot34$ and are prime to $p$.
Forgetting the auxiliary basis takes the quotient by
$\mathrm{GL}_2(\mathbb F_3)$ of order $48$, also prime to $p$.
At a point with stabilizer, the effective tame stabilizer acts
on a local parameter through a cyclic group of roots of unity.
One obtains such a parameter by averaging with its tangent
character, and its power of degree the stabilizer order is an
invariant parameter. Thus the coarse curve is smooth. The generic
curve is geometrically connected, since the analytic quotient is
connected. The geometric special fibre is connected by proper
smooth specialization, hence irreducible by smoothness. The four
distinct cusp types are preserved by the prime-to-$p$ level. The functions $f_0,k_0$
and their inverses are regular off the cusps. Indeed their divisors
in characteristic zero are cuspidal and they have vertical order zero
by their unit leading coefficients at the cusp. The same argument
applies to $A$ with simple poles at the four cusps. The vertical
order can be read in the integral Laurent expansion by removing the
cusp pole, reducing at the generic point of the special fibre and using
injectivity into the Laurent series field at a smooth cusp.
The four expansions of $A$ agree in the corresponding parameters by
Atkin--Lehner invariance. Thus $A$ has degree four also in characteristic
$p$, and the lift $A=9$ cannot reduce to a cusp.

At $A=9$ we have
\[
 F_1=34,\quad K_3=136,\quad
 F_1^2-68=64\cdot17,\quad K_3^2-64=2^{11}\cdot9 .
\]
Both discriminants are units. The four translates under the involutions
are therefore distinct by the formulas for $f_0,k_0$. Hence $A$ is
unramified there. This is true also before passage to the coarse curve.
An automorphism of order three cannot fix a cyclic subgroup of order two,
by its polynomial $X^2+X+1$ on the two-torsion. If an automorphism $i$
with $i^2=-1$ preserves the level, the order-two part is $\ker(1+i)$.
The endomorphism $1+i$ carries the order-seventeen part to itself,
and carries the full two-torsion onto that same subgroup of order two.
This would give a fixed point of $W_2$. These exhaust extra automorphisms
since $p\ge5$. Consequently $T-1/9$ is a local parameter on the
rigidified curve as well. The functions $M,M^{-1}$ and every $a_j$
are regular here by their formulas, since at $T=1/9$ the factors
$1-2T$ and $1-2T-T^2$ are $7/9$ and $62/81$.

We recall the local description of the cyclic $p$-correspondence from
\cite[Theorems~6.6.1, 6.6.2(1) and 13.4.6--13.4.7]{km74}, using auxiliary
full level three. This is prime to $p$ and makes the moduli problem representable. At the points in question the rigidified level has trivial stabilizer, so an auxiliary lift along this finite \'etale cover leaves the completed strictly henselian local ring unchanged. The source map is finite flat of degree
$p+1$. On the two components the source and target are respectively
the identity and Frobenius, with roles reversed on the other component.
The diamond factor on the transpose fixes cyclic level. Thus the target
of every point over our reduced source also has $A=9$. On the
ordinary part where the target is a parameter, $\dd\log T$ is divisible
by $p$ in that parameter, so $R_D$ is in $p^2$ times the local ring.
On the canonical ordinary branch the source is a parameter.
Here is the precise calculation of the complementary unit assertion.
Write $\phi:E\to E'$ for the isogeny, choose local generating
invariant differentials $\omega,\omega'$ and set
$\phi^*\omega'=u\omega$. The Kodaira--Spencer isomorphism on the
fine moduli curve \cite[\S10.13.10]{km74} gives units $b,b'$ on
the source and target discs with
\[
 \langle\omega,\nabla\omega\rangle=b\,\dd\log T,\qquad
 \langle\omega',\nabla\omega'\rangle=b'\,\dd\log T_D.
\]
Here $\nabla$ is the Gauss--Manin connection and the brackets are
the de Rham cup pairing. Both logarithmic differentials are bases
on their respective discs because $T$ is a unit and unramified
at each reduction. Pull back to the correspondence. Horizontality
of pullback and the degree formula for the pairing give
\[
 p b'\,\dd\log T_D
  =\langle u\omega,\nabla(u\omega)\rangle
  =u^2 b\,\dd\log T,
\]
since $\langle\omega,\omega\rangle=0$. These identities may be
taken first in characteristic zero. For the dual isogeny let
$\widehat\phi^*\omega=\widehat u\omega'$. Then $u\widehat u=p$
by composition, and $\widehat u$ is a unit because the dual is
separable in the special fibre. Hence
$R_D=\widehat u^{\,2}b'/b$ is a regular unit.

At a supersingular crossing the special fibre has two transverse
branches, of multiplicity one, by the local equations in
\cite[Theorem~13.4.6]{km74} with $n=1$. The completed strictly
henselian local ring is regular by \cite[Theorem~6.6.2(1)]{km74}.
Indeed the completed special fibre in source and target parameters
$X,Y$ has equation
$(X^p-Y)(X-Y^p)=0$. Its two factors have independent linear
parts. The regular local ring is factorial, and these two
height-one components exhaust the divisor of $p$ with multiplicity
one. Factoring $p$ therefore gives parameters $a,b$
with $ab=p$ after absorbing a unit. The ring is $W(\overline{\mathbb F}_p)
[[a,b]]/(ab-p)$ by completeness and dimension. Here $W$ denotes the ring of Witt
vectors. The map from that power series quotient is surjective
since $a,b$ generate the maximal ideal. It is injective since the
domain is a two-dimensional regular local ring and the image also
has dimension two. For $z=T-1/9$,
$z'=T_D-1/9$ the component descriptions give
\[
 z=aU+b^p V,\qquad z'=bU'+a^p V'
\]
with units $U,V,U',V'$. In fact these expressions first hold on the
two axes, and a multiple of $ab$ may then be absorbed into the linear
term. The relative derivation $\delta=a\partial_a-b\partial_b$ gives
$\delta\log T=aU_1$, $\delta\log T_D=bV_1$ with units $U_1,V_1$.
For example $\delta\log T$ vanishes on $a=0$ by inseparability and
its quotient by $a$ has nonzero reduction at the crossing by the
linear term. In the fraction field the derivation is nonzero, so
it computes the quotient of the two relative differentials. In
particular
\[
 R_D=p\,\frac{aU_1}{bV_1}=a^2\,\frac{U_1}{V_1}.
\] This proves regularity there too.
The completed semilocal algebra over the source is a product of
the completed rings just considered. In every factor $R_D a_j(T_D)/M_D$
is regular. The trace of its multiplication endomorphism therefore
belongs to the completed source ring by finite flatness. Membership
descends by faithful flatness of strict henselization and completion,
by clearing a denominator and contracting its principal ideal. Thus
$\mathcal T_j$ belongs to the indicated local ring.

The cusp calculation is explicit. If $q'$ is a target parameter
and $E(q)=\partial\log T(q)$, then
\[
 R_D=p\frac{E(q)}{E(q')}\frac{\dd\log q}{\dd\log q'}.
\]
Thus the scalar multiplying $E(q)/E(q')$ is $1$ for $q'=q^p$ and
$p^2$ for $(q')^p=q$. At the cusp the branch $\tau\mapsto p\tau$ contributes
$F(q)a_j(T(q^p))/F(q^p)$ by \eqref{modform74}.
Each of the other branches $\tau\mapsto(\tau+i)/p$ contributes
$p^2 F(q)a_j(T(q_i))/F(q_i)$, where $q_i=\exp(2\pi i(\tau+i)/p)$.
Indeed the cyclic subgroup of order $34$ generated by $1/34$ in the
lattice description maps to the standard subgroup in all cases.
These latter terms are divisible by $p^2$ in the integral Puiseux
series ring, and their sum is a series in $q$. Lemma~\ref{cusp74}
therefore proves the congruence at the cusp. To pass to the generic
point of the special fibre, write the difference as $a/b$ in the
fraction field of the cusp local ring. Both sides have nonnegative
vertical valuation by regularity at the reduction of $P$. We can
thus cancel powers of $p$ so that $b\notin(p)$. The expansion of
$a$ is divisible by $p^2$. Injectivity of the completed expansion
on the special fibre, applied twice, gives $a\in(p^2)$ and hence
vertical valuation at least two for the difference.
The local ring in the assertion has prime ideal $(p)$, so divisibility
there follows by reducing modulo $p$ and then repeating after division
by $p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{plain74}]\phantomsection\label{prove74}
Fix embeddings of the algebraic numbers in $\mathbb C$ and
$\overline{\mathbb Q}_p$. Write $\omega=\sqrt{-102}$ with positive
imaginary part. The lattice
$\mathbb Z+\mathbb Z\tau_*$ has multiplier ring
$\mathcal O=\mathbb Z[\omega]$, since $\omega=34\tau_*$ and
$\omega\tau_*=-3$ and this order is maximal. The subgroup $C$
generated by $1/34$ is stable under $\mathcal O$ and is killed by
$\omega$. At each $\ell=2,17$ its order-$\ell$ part is the kernel of
the ramified prime ideal above $\ell$. In fact $\omega$ kills exactly
one line of $E[\ell]$ since $\ell$ divides its norm only once.
We recall the ordinary and supersingular alternatives for complex
multiplication \cite{lang74} and verify their application here.
By the noncuspidal reduction of $P$ above, after a finite extension
one may lift the point to the fine moduli space, and the universal
elliptic curve gives good reduction. All endomorphisms extend over
the valuation ring by the extension property of an abelian scheme.
If $p$ is inert, then $\mathcal O/p\mathcal O=\mathbb F_{p^2}$.
Ordinary reduction would give an action of this field on the
one-dimensional $\mathbb F_p$-space of geometric $p$-torsion points.
There is no unital field homomorphism
$\mathbb F_{p^2}\to\mathbb F_p$, so the reduction is supersingular.
For split $p$ the explicit isogeny below has a separable dual of
degree $p$ after reduction, proving ordinarity.

For inert $p$, over $z=0$ the crossing equation gives
$aU=-b^pV$. Since $U,V$ are units, the two valuations satisfy
$v_p(a)=p\,v_p(b)$ and $v_p(a)+v_p(b)=1$. Solving gives
$v_p(a)=p/(p+1)$ and $v_p(b)=1/(p+1)$. Every summand of the trace
has valuation at least $2p/(p+1)>1$. The trace value is rational by invariance. It is also unramified locally,
because the point lifts uniquely in its residue disc with $T=1/9$
by the local parameter calculation. Thus it belongs to $p^2$ times
the integers of that unramified field. Lemma~\ref{local74} now
gives the assertion in this case.

For split $p$, the reduced primitive positive forms of discriminant
$-408$ are exactly
\[
 (1,0,102),\quad (2,0,51),\quad (3,0,34),\quad (6,0,17).
\]
Indeed in $(a,b,c)$ it suffices to take $a\le\sqrt{408/3}$ and $b$
even with $|b|\le a\le c$ and $4ac=b^2+408$. By reduction and the
form--ideal correspondence \cite[Chapter~1]{cox74}, a split prime
has one of the displayed representations, unique up to signs since
each class is its own inverse and the only units are $\pm1$.
More explicitly the ideal $I_d=(d,\omega)$ has norm $d$, and
$N(du+v\omega)/d=du^2+(102/d)v^2$. A prime ideal over $p$ has
inverse class represented by exactly one $I_d$, so their product
has a generator of this form. The conjugate ideal gives the
conjugate generator since $\overline I_d=I_d$. This accounts for
both signs and shows that $du^2$ is well defined. The
triples $((2/p),(p/3),(p/17))$ in this order are
\[
 (+,+,+),\quad(-,-,+),\quad(-,+,-),\quad(+,-,-).
\]
For the first sign, the odd variable in the term with odd
coefficient has square $1$ modulo $8$. The other term contributes
either zero or its coefficient modulo $8$. The possible pairs of
residues of $p$ are therefore $\{1,7\},\{3,5\},\{3,5\},\{1,7\}$.
For the second sign, reduce the coefficient prime to $3$ modulo $3$.
For the third, $p\equiv du^2\bmod17$ with $17\nmid u$, so the sign
is $(d/17)$. This recovers the four rows of Sun's table.

Write $p=du^2+(102/d)v^2$. If $d=1,2$, take
$e=d$, $\pi=eu+v\omega$. If $d=3,6$, take $e=102/d$,
$\pi=ev+u\omega$. In both cases $e$ divides $34$ and the norm of
$\pi$ is $ep$. Choose its conjugate if necessary so that $v_p(\pi)=1$
in the embedding determined by its action on the invariant differential.
Its prime-to-$p$ kernel is $C[e]$ by ramification, and its $p$-kernel
is the canonical subgroup $D$. Indeed the reduction of the degree-$p$
factor is inseparable by the differential, and its dual is separable.
In detail, the degree-$e$ factor is prime to $p$ and has unit
differential multiplier. Hence the multiplier of the degree-$p$
factor has valuation one. Its dual has valuation zero because
their product is $p$. This also verifies ordinarity. The connected
kernel is the unique canonical kernel, since on the canonical
component the source map is an isomorphism on completed ordinary
discs and the reduction of this kernel is the Frobenius kernel.
Factor this endomorphism through $E/D$ and then through its
distinguished order-$e$ subgroup. This last quotient returns the
original level point after applying $W_e$ to the target. At primes
dividing $34/e$ the level line is preserved by $\pi$, and at
$\ell\mid e$ the image of the full $\ell$-torsion under $\pi$ is
$C[\ell]$, since $\pi$ acts there by a nonzero multiple of $\omega$.
Consequently $T_D=T$ at $P$ and $M/M_D$ is $+1$ for $e=1,2$ and
$-1$ for $e=17,34$.

To determine $R_D$ exactly, compose the local branch with $W_e$.
Its matrix has determinant $ep$ and fixes $\tau_*$ after a change
of representative by $\Gamma_0(34)$. If its bottom row is $(c,d')$,
the lattice map for a matrix of determinant $ep$ multiplies by
$ep/(c\tau+d')$. Indeed the two target generators multiplied by
$c\tau+d'$ generate an index-$ep$ sublattice of the source lattice.
At the fixed point $|c\tau_*+d'|^2=ep$, so this multiplier is the
conjugate of $c\tau_*+d'$ and equals $\pm\pi$ by the construction
of the quotient. Explicitly, for $\pi=eX+Y\omega$ one can take
\[
 \begin{pmatrix} eX&3Y\\ -34Y&eX\end{pmatrix}.
\]
It fixes $\tau_*$, has determinant $ep$ and gives multiplication by
$\pi$ there, hence has the specified kernel and level action.
To check that its derivative computes the desired branch, restrict
to a simply connected analytic disc about $\tau_*$ with no elliptic
stabilizer. The order-$p$ subgroups are locally constant in the
marked torsion. The displayed matrix and the composed quotient
have the same kernel and level action at the centre, so these
data agree throughout the disc. Their target maps to the coarse
modular curve consequently agree as germs.
Thus $c\tau_*+d'=\pm\bar\pi$ and the derivative of the branch is
$ep/\bar\pi^2=\pi^2/(ep)$. Since $T$ is invariant under $W_e$ and
unramified here, $R_D=\bar\pi^2/e$.
The noncanonical terms vanish modulo $p^2$ by Lemma~\ref{local74}
and its proof. The canonical term gives
\[
 \mathcal T_j(P)\equiv
 \frac{M}{M_D}\frac{\pi^2+\bar\pi^2}{e}c_j
 =(4du^2-2p)c_j\pmod {p^2}.
\]
In the last equality the sign change replaces $4ev^2-2p$ by its
negative for $d=3,6$, since
$2p-4ev^2=2(du^2+ev^2)-4ev^2=4du^2-2p$ in those cases.
Finally the congruence in Lemma~\ref{local74} can be evaluated at
the lift $P$ in the valuation ring because its denominators are
units there. The evaluated sum is rational and the contraction of
$p^2$ to $\mathbb Z_p$ is $p^2\mathbb Z_p$ even after a ramified
extension. This proves Theorem~\ref{plain74}.
\end{proof}

\section{Examples and scope}
The case $n=1$ in Theorem~\ref{T} gives $435257$. At $n=2$ the
normalized integer is
\[
 \frac{435257\cdot188356+2(435257+2800512)\cdot73^2}{6}
 =19411682249.
\]
At $p=3$ the character vanishes and the prime formula reads
$L(3)\equiv-3\cdot31495\equiv6\pmod9$.
The prime denominators of $m$ explain why the same substitution at
$7$ or $31$ is unavailable.

For the unweighted sum take $p=23=6+17$. The sign in the last step
of the trace matters here. We have $e=17$ and
$4ev^2-2p=22$, whereas $h_p=-22$. Thus the first block has residue
$507$ modulo $529$ and the next has residue
$-22\cdot 2\cdot73^2/434^2\equiv 277\pmod {529}$.
At $p=11$ every block vanishes modulo $121$, even when its first
term is a unit. These examples illustrate the two reduction types
in Section~\ref{trace74}.

\section{Code and reproducibility}
The computational supplement \cite{softwareSeries} contains the code and reference outputs for this paper in directory \texttt{C74}. From the archive root run \texttt{python3 replay.py --paper 74} with assertions enabled. The full archive, including the instructions for independent checks, is available at \href{https://doi.org/10.5281/zenodo.25704917}{doi:10.5281/zenodo.25704917}.
A separate CUDA run on an NVIDIA GeForce RTX 3050 reproduced the CPU digest for the $5{,}129$ weighted prime sums, including the $5{,}128$ rows to which the unweighted comparison also applies.

\subsection*{Exact calculations}
Run the following commands with Python 3 and SymPy 1.14.0,
keeping assertions enabled.
\begin{verbatim}
python3 verify.py
python3 input74.py
python3 level74.py
\end{verbatim}
The first program checks the divergences, the residue identities,
the two half-digit evaluations and all eight exceptional sums for
Theorem~\ref{T}. The second performs the finite cusp calculations of
Section~\ref{unweighted74}. The third verifies the rational identities
for the differential equations and enumerates the reduced forms.

\subsection*{Arithmetic checks}
In addition to the symbolic identities, the third program evaluates the two
sides of Theorem~\ref{plain74} using integer recurrences for the
coefficients and direct searches for the representations. The test
covers all 163 admissible primes up to 997, including $5,11,73$.
For $p<65$, $65\le p<300$ and $p\ge300$, respectively, the block
indices start at zero and end at $2p+1$, $7$ and $1$. All 1472
comparisons agree. The counts of primes for the inert case and the
cases $d=1,2,3,6$ are $75,16,22,25,25$, respectively. These comparisons
check the normalization and signs independently of the proof.

For a larger check of both prime formulas use a C++ compiler.
\begin{verbatim}
g++ -O3 -x c++ pairs.cu -o pairs
python3 pairs.py ./pairs
\end{verbatim}
The same source also compiles with the CUDA compiler.
The accompanying GPU record comes from an earlier run on an
RTX 3050 Laptop GPU. We repeated the CPU calculation for this
edition and compared the digest of the complete ordered output
with both archived records. The two devices use the same recurrence.

To avoid repeated modular division let $g_k=k!U_k$. Replacing $k$ by $k-1$
in the recurrence of Section~\ref{residues} and multiplying by $(k-1)!$ gives
\[
 g_k=73(2k-1)g_{k-1}-3025(k-1)^2g_{k-2},\qquad
 g_0=1,\quad g_1=73 .
\]
Also $k!B_k=(4k-2)(k-1)!B_{k-1}$. The common denominator
$m^k(k!)^3$ changes by the factor $mk^3$ on appending term $k$.
Multiply the running numerator by that factor and add
$(k!B_k)g_k^2$, including $a+bk$ for the weighted sum.
Reduce after each multiplication so that products of two residues
are below $50000^4<2^{63}$. At $k=p-1$ the denominator is a unit
modulo $p^2$. The comparisons from $5$ through $50000$ cover $5129$
weighted and $5128$ unweighted cases, with $p=17$ appearing only in
the first count. These larger tests check signs and normalizations.

\section{Provenance statement}
This joint research article was developed with substantial assistance from OpenAI's ChatGPT and Codex in mathematics, writing and testing. The text combines human writing and AI-generated material. Some parts of this contribution have been checked and understood by a human. No formal verification of the general arguments or independent peer review is claimed.

\end{document}